\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,hyperref,tikz,booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\cge}{\succeq}
\title[Two-row monomial immanants on $TP_2$ matrices]{Two-row monomial immanants\\ are nonnegative on $TP_2$ matrices}
\author{Vamshi Jandhyala}
\date{13 December 2026}
\begin{document}
\begin{abstract}
Stembridge asked in 1992 whether a monomial immanant $\phi^\lambda[A]$ is nonnegative whenever every minor of $A$
of order at most $\ell(\lambda)$ is nonnegative. We answer the question affirmatively for every partition with at
most two rows: if all entries and all $2\times2$ minors of $A$ are nonnegative, then $\phi^{(a,b)}[A]\ge0$. For
$a>b$ this is the inequality $ab\,S_{a,b}(A)\ge n\,C_n(A)$ between the total weight of permutations of cycle type
$(a,b)$ and of $n$-cycles. The proof is a charging argument. In a multiplicative parametrisation of $TP_2$ matrices
each permutation weight becomes a monomial, each $n$-cycle, with a marked vertex, splits its weight into polynomial
portions with nonnegative coefficients along two trajectories, and each portion is sent by the switch-and-rewind map
of Ganesh and Nguyen to a permutation of type $(a,b)$ with a marked vertex on each cycle. A nesting property of the rectangles swept by
the switches shows that no recipient receives more than its own weight, coefficient by coefficient.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

For a class function $f$ on the symmetric group $\mathfrak S_n$ and an $n\times n$ matrix $A=(a_{ij})$, the
\emph{immanant} is $f[A]=\sum_{\sigma\in\mathfrak S_n}f(\sigma)\wt_A(\sigma)$, where
$\wt_A(\sigma)=\prod_i a_{i\sigma(i)}$. For a partition $\lambda$ of $n$, the \emph{monomial immanant}
$\phi^\lambda[A]$ uses the class function $\phi^\lambda$ whose Frobenius characteristic is the monomial symmetric
function $m_\lambda$; equivalently, the $\phi^\lambda$ form the basis of class functions dual to the Young
permutation characters $\eta^\mu=\mathrm{Ind}_{\mathfrak S_\mu}^{\mathfrak S_n}1$ \cite{Stembridge1992}. Write
$TP_r$ for the set of real matrices all of whose minors of order at most $r$ are nonnegative. Stembridge
conjectured that $\phi^\lambda[A]\ge0$ for every totally nonnegative matrix $A$ \cite[Conj.~2.1]{Stembridge1992},
and asked whether far fewer minors suffice.

\medskip\noindent\textbf{Question} (Stembridge \cite[Question~2.9]{Stembridge1992}). If $A\in TP_r$ and
$\lambda$ has at most $r$ rows, is $\phi^\lambda[A]\ge0$?

\medskip
Stembridge settled the rectangles $\lambda=(a^r)$ and, for $r=2$, checked every shape with $n\le5$ by computer
\cite{Stembridge1992}. Dong, Wu and Gao settled all hooks \cite{DongWuGao2026}. For two-row shapes the question had
been open beyond $n=5$; an earlier preprint \cite{Jandhyala2026} settled $n\le8$ by exact certificates, together
with matrices of rank at most two. Under the stronger hypothesis that $A$ is totally nonnegative, the two-row case
is older: Wolfgang proved Stembridge's interval-product form of the conjecture for every two-row shape
\cite[Prop.~2.2.2]{Wolfgang1997}, Ganesh and Nguyen recently gave a proof of Stembridge's monomial character
conjecture for two-row partitions through the diagrams of McDonough, Pylyavskyy and Wang \cite{GaneshNguyen2026},
and Pylyavskyy has proved the interval-product form for every partition with at most four columns
\cite{Pylyavskyy2026}. Tang has posted a proof of Stembridge's conjecture for every partition on totally
nonnegative matrices \cite{Tang2026}. All of these use the full total nonnegativity of $A$. The question for two-row shapes asks
whether nonnegative entries and nonnegative $2\times2$ minors are enough. They are.

\begin{theorem}\label{thm:main}
Let $\lambda$ be a partition with at most two rows. Then $\phi^\lambda[A]\ge0$ for every $A\in TP_2$.
\end{theorem}

One-row shapes are trivial and rectangles $(a,a)$ are Stembridge's, so the content is $\lambda=(a,b)$ with
$a>b\ge1$ (the hooks with $b=1$ are included, which gives a second proof for them). For these
shapes $\phi^{(a,b)}$ is supported on two cycle types (Lemma~\ref{lem:reduction}) and
\begin{equation}\label{eq:F}
  \phi^{(a,b)}[A]=F_{a,b}(A):=ab\,S_{a,b}(A)-n\,C_n(A),
\end{equation}
where $S_{a,b}$ is the sum of $\wt_A$ over permutations of cycle type $(a,b)$ and $C_n$ the sum over $n$-cycles.
There are $n!/(ab)$ permutations of the first kind and $(n-1)!$ of the second, so both terms of \eqref{eq:F} count
$n!$ weighted objects, and the theorem says that \emph{on $TP_2$ matrices a permutation of cycle type $(a,b)$ weighs
at least as much as an $n$-cycle, on average}. At the all-ones matrix the two averages agree; for $(a,b)=(4,2)$,
$8\cdot90-6\cdot120=0$.

\subsection*{The idea}
Count with marks. A \emph{source} is an $n$-cycle with one marked vertex, and a \emph{target} is a permutation of
type $(a,b)$ with one marked vertex on each cycle. There are $n$ marked copies of each $n$-cycle and $ab$ of each
permutation of type $(a,b)$, so $F_{a,b}$ is the total target weight minus the total source weight. Merging the two
cycles of a target by swapping the images of a vertex on each cycle gives an $n$-cycle, and the weight changes by a
$2\times2$ minor times the product of the unchanged entries. On a $TP_2$ matrix, replacing a crossing pair of
arrows by the uncrossed pair with the same tails and heads never decreases the weight, and the reverse never
increases it. The difficulty, which defeated term-by-term comparisons and induction through Schur complements
\cite[\S6]{Jandhyala2026}, is that no rule sending each source to a single target by one switch respects the capacity of every target on
every $TP_2$ matrix.

The proof here lets each source spread its weight over several targets. Follow the marked vertex $i$ of a source
$\sigma$ and the vertex $\sigma^b(i)$ in parallel, step by step, until the first step at which the two arrows
cross. At each earlier step the arrows are uncrossed, and swapping their heads would split $\sigma$ into an
$a$-cycle and a $b$-cycle of no larger weight; at the crossing step the swap gives a target of no smaller weight. The
source sends a portion of its weight to each of these targets (Figure~\ref{fig:traj}). The
switch, and the walk back along the target that places its marks, adapt the construction Ganesh and Nguyen use for
totally nonnegative matrices, where each marked source tangle is switched once, at the first segment its two
strands share, and goes to a single target \cite[\S4]{GaneshNguyen2026}. Here the switch is applied to marked
permutations at several times. What is new
is the splitting of each weight into polynomial portions and the nesting lemma that stops the portions from
overloading a target. In a multiplicative
parametrisation of $TP_2$ matrices every weight is a monomial in variables $x_{kl}=1+q_{kl}$, and every portion is a
polynomial in the $q_{kl}$ with nonnegative coefficients. The key fact (Lemma~\ref{lem:nest}) is that when one
target is reached from several sources, at increasing switch times, the rectangles of cuts that determine the
portions shrink, and this is exactly what is needed to show that each target can pay for everything it receives.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.6cm,y=0.75cm,>=stealth,every node/.style={font=\small}]
\draw[->] (-0.3,0.5) -- (2.6,0.5) node[right]{$t$};
\draw[->] (-0.3,0.5) -- (-0.3,5.6) node[above]{label};
\foreach \y in {1,...,5}{\draw (-0.35,\y) -- (-0.25,\y) node[left=3pt]{$\y$};}
\foreach \x in {0,1,2}{\draw (\x,0.45) -- (\x,0.55) node[below=3pt]{$\x$};}
\fill[blue!12] (0,1) rectangle (0.97,4);
\draw[thick,blue,->] (0,1) -- (1,2);\draw[thick,blue,->] (1,2) -- (2,4);
\draw[thick,red,->] (0,4) -- (1,5);\draw[thick,red,->] (1,5) -- (2,3);
\foreach \p in {(0,1),(1,2),(2,4)}{\fill[blue] \p circle (1.6pt);}
\foreach \p in {(0,4),(1,5),(2,3)}{\fill[red] \p circle (1.6pt);}
\node[blue,below right] at (2,4) {$X_t=\sigma^t(1)$};
\node[red,below right] at (2,3) {$Y_t=\sigma^{t+2}(1)$};
\node at (0.5,5.35) {uncrossed};
\node at (1.5,5.35) {crossing};
\end{tikzpicture}
\caption{The source $\sigma=(1\,2\,4\,5\,3)$ with mark $1$, for $(a,b)=(3,2)$. Step $0$ ($1\to2$, $4\to5$) is
uncrossed; swapping its heads gives the target $(1\,5\,3)(2\,4)$, of no larger weight, which receives a portion of $\wt(\sigma)$.
Step $1$ ($2\to4$, $5\to3$) is the first crossing; swapping gives the target $(1\,2\,3)(4\,5)$, of no smaller weight, which
receives the rest. The shaded band of tails at step $0$ is one side of the rectangle $R_0$ of
Section~\ref{sec:rect}.}\label{fig:traj}
\end{figure}

Section~\ref{sec:setup} recalls the reduction \eqref{eq:F} and the parametrisation, Section~\ref{sec:rect} sets up
the rectangles and a splitting identity, Section~\ref{sec:charge} defines the charging, Section~\ref{sec:nest}
proves the nesting lemma, and Section~\ref{sec:proof} completes the proof. Section~\ref{sec:remarks} explains why
the argument of \cite{GaneshNguyen2026} cannot be transported literally, and records the computational audit.

\section{The reduction and the parametrisation}\label{sec:setup}

\begin{lemma}[{\cite[Lemma 2.1]{Jandhyala2026}, \cite[Lemma 4.1]{GaneshNguyen2026}}]\label{lem:reduction}
Let $a>b\ge1$ and $n=a+b$. The class function $\phi^{(a,b)}$ takes the value $ab$ on permutations of cycle type
$(a,b)$, the value $-n$ on $n$-cycles, and $0$ elsewhere. Hence \eqref{eq:F} holds.
\end{lemma}
\begin{proof}
Call the proposed function $f$ and use $\langle g,h\rangle=\sum_\rho g(\rho)h(\rho)/z_\rho$ over cycle types, with
$z_{(a,b)}=ab$ and $z_{(n)}=n$. The value $\eta^\mu(\rho)$ is the number of ordered set partitions of $[n]$ into
blocks of sizes $\mu_1,\mu_2,\dots$, each a union of cycles of a permutation of type $\rho$. For $\rho=(n)$ this is
$1$ if $\mu=(n)$ and $0$ otherwise. For $\rho=(a,b)$ the only possibilities are $\mu=(n)$ and $\mu=(a,b)$, one way
each, since $a\ne b$ forces the block of size $a$ to be the $a$-cycle. So $\langle\eta^\mu,f\rangle$ is $1-1=0$
for $\mu=(n)$, $1$ for $\mu=(a,b)$ and $0$ otherwise, and $f$ is the dual basis element $\phi^{(a,b)}$. Equivalently, $m_{(a,b)}=p_ap_b-p_{a+b}$.
\end{proof}

Index rows and columns by $1,\dots,n$. A \emph{cut} is a pair $(k,l)$ with $1\le k,l\le n-1$; think of it as the
point between rows $k,k+1$ and columns $l,l+1$. For variables $q=(q_{kl})$ put $x_{kl}=1+q_{kl}$ and
\[
 A(q)_{ij}=\prod_{k<i,\ l<j}x_{kl}.
\]
\begin{lemma}\label{lem:param}
If $\phi^\lambda[A(q)]\ge0$ for every $q\ge0$, then $\phi^\lambda[M]\ge0$ for every $M\in TP_2$.
\end{lemma}
\begin{proof}
Let $M$ have positive entries and nonnegative $2\times2$ minors. Put
$x_{kl}=M_{kl}M_{k+1,l+1}/(M_{k,l+1}M_{k+1,l})$, which is at least $1$. Telescoping gives
$A(q)_{ij}=M_{ij}M_{11}/(M_{i1}M_{1j})$, so $M=D_1A(q)D_2$ with positive diagonal $D_1,D_2$, and every permutation
weight, hence $\phi^\lambda$, is multiplied by the same positive number. For general $M\in TP_2$, let
$K_\varepsilon=(\varepsilon^{(i-j)^2})$ with $0<\varepsilon<1$. Its entries are positive, and for $i<i'$, $j<j'$
the ratio $K_{ij}K_{i'j'}/(K_{ij'}K_{i'j})=\varepsilon^{-2(i'-i)(j'-j)}$ exceeds $1$, so $K_\varepsilon\in TP_2$. By
Cauchy-Binet every $2\times2$ minor of $K_\varepsilon MK_\varepsilon$ is a sum of products of $2\times2$ minors of
the three factors, so the product lies in $TP_2$; if $M\ne0$ its entries are positive. Letting
$\varepsilon\to0$, $K_\varepsilon\to I$ and continuity gives the claim. For $M=0$ there is nothing to prove.
\end{proof}
The same normalisation and density argument, with additive differences in place of the ratios $x_{kl}$, is
Stembridge's \cite[p.~1087]{Stembridge1992}, as is the idea of asking for nonnegative coefficients. The
multiplicative form is used here because it makes every
permutation weight a monomial.

For a permutation $\sigma$ and a cut $(k,l)$ let
\[
 N_\sigma(k,l)=\#\{i\le k:\sigma(i)\le l\},\qquad S_\sigma(k,l)=\#\{i>k:\sigma(i)>l\}.
\]
Then $\wt_{A(q)}(\sigma)=\prod_{k,l}x_{kl}^{S_\sigma(k,l)}$, because $a_{i\sigma(i)}$ contains $x_{kl}$ exactly when
$k<i$ and $l<\sigma(i)$. Counting the rows below $k$ gives $S_\sigma-N_\sigma=n-k-l$, which does not depend on
$\sigma$. Dividing every weight by the common factor $\prod_{k,l}x_{kl}^{\max(0,n-k-l)}$ leaves the
\emph{normalised weight}
\begin{equation}\label{eq:W}
 W_\sigma=\prod_{k,l}x_{kl}^{\min(N_\sigma(k,l),\,S_\sigma(k,l))}.
\end{equation}
Write $P\cge Q$ when $P-Q$ is a polynomial in the $q_{kl}$ with nonnegative coefficients. By
Lemmas~\ref{lem:reduction} and~\ref{lem:param}, Theorem~\ref{thm:main} follows from
\begin{equation}\label{eq:G}
 G_{a,b}:=\sum_{\text{targets}}W_\tau-\sum_{\text{sources}}W_\sigma\ \cge\ 0\qquad(a>b\ge1),
\end{equation}
where sources and targets are the marked objects of Section~\ref{sec:intro}: each $n$-cycle appears $n$ times and
each permutation of type $(a,b)$ appears $ab$ times, so the left side is $F_{a,b}(A(q))$ divided by the common
factor. For $b\ge2$ this coefficientwise statement was conjectured in \cite[Conj.~7.1]{Jandhyala2026}.

\section{Rectangles and a splitting identity}\label{sec:rect}

Two arrows $u\to u'$ and $v\to v'$ of a permutation, with $u\ne v$, determine the \emph{rectangle} of cuts
\[
 R=[\min(u,v),\max(u,v))\times[\min(u',v'),\max(u',v')),
\]
and we write $P(R)=\prod_{(k,l)\in R}x_{kl}$. The pair is \emph{uncrossed} if $u<v$ and $u'<v'$ or $u>v$ and
$u'>v'$, and \emph{crossing} otherwise.

\begin{lemma}\label{lem:swap}
Let $\sigma$ contain the crossing pair $u\to v'$, $v\to u'$, and let $\tau$ agree with $\sigma$ except that
$u\to u'$, $v\to v'$, an uncrossed pair with the same rectangle $R$. Then $W_\tau=W_\sigma P(R)$.
\end{lemma}
\begin{proof}
Take $u<v$ and $u'<v'$. At a cut $(k,l)\in R$ the arrow $u\to u'$ counts in $N_\tau$ and $v\to v'$ counts in
$S_\tau$, while neither of $u\to v'$, $v\to u'$ counts in $N_\sigma$ or $S_\sigma$; all other arrows are common. So
$N$ and $S$ both rise by one and so does their minimum. At a cut outside $R$, either both tails lie on the same side
of $k$ or both heads lie on the same side of $l$, and in each case the two pairs of arrows contribute equally to
$N$ and to $S$.
\end{proof}

Fix an $x$-monomial $W$. A list $\mathcal R=(R_1,\dots,R_s)$ of rectangles, repetitions allowed, is
\emph{feasible for $W$} if $\prod_iP(R_i)$ divides $W$. For a feasible list put
\[
 B_W(\mathcal R)=\frac{W}{\prod_iP(R_i)}\prod_i\bigl(P(R_i)-1\bigr).
\]
Each factor $P(R)-1=\prod_{R}(1+q_{kl})-1$ has nonnegative coefficients in $q$, so $B_W(\mathcal R)\cge0$, and
$B_W(\varnothing)=W$.

\begin{lemma}\label{lem:split}
Let $\mathcal R$ be feasible for $W$.
\begin{enumerate}
\item If $(\mathcal R,R)$ is feasible, then $B_W(\mathcal R)=B_W(\mathcal R)/P(R)+B_W(\mathcal R,R)$, and both
 summands are $\cge0$. In particular $B_W(\mathcal R)\cge B_W(\mathcal R,R)$.
\item If $\mathcal R'$ is obtained from $\mathcal R$ by replacing one rectangle $R$ by a rectangle $R'\subseteq R$,
 then $\mathcal R'$ is feasible and $B_W(\mathcal R)\cge B_W(\mathcal R')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) is the identity $1=1/P+(P-1)/P$ multiplied by $B_W(\mathcal R)$; the first summand is
$B_W(\mathcal R)/P(R)$, a polynomial with nonnegative coefficients because $(\mathcal R,R)$ is feasible. For (2),
feasibility is clear. Let $C=B_W(\mathcal R)/(P(R)-1)$, which has nonnegative coefficients. Then
$B_W(\mathcal R)=C\,(P(R)-1)$ and $B_W(\mathcal R')=C\,P(R\setminus R')\,(P(R')-1)=C\,(P(R)-P(R\setminus R'))$, and
the difference is $C\,(P(R\setminus R')-1)\cge0$.
\end{proof}

\section{The charging}\label{sec:charge}

Fix $a>b\ge1$ and a source $(\sigma,i)$. Define the two trajectories
\[
 X_t=\sigma^t(i),\qquad Y_t=\sigma^{t+b}(i)\qquad(t\ge0),
\]
and call step $t$ the pair of arrows $X_t\to X_{t+1}$, $Y_t\to Y_{t+1}$, with rectangle $R_t$. Let $c$ be the first
step that is crossing. It exists and $c<n$: if steps $0,\dots,n-1$ were all uncrossed, the sign of $X_t-Y_t$ would
be constant for $0\le t\le n$, but $\sum_{t<n}X_t=\sum_{t<n}Y_t$, since both run over all labels.

\begin{lemma}\label{lem:feasible}
The list $(R_0,\dots,R_{c-1})$ is feasible for $W_\sigma$.
\end{lemma}
\begin{proof}
Up to time $c$ the order of $X_t$ and $Y_t$ is constant; say $X_t<Y_t$. At a cut $(k,l)\in R_t$, $t<c$, the arrow
$X_t\to X_{t+1}$ counts in $N_\sigma(k,l)$ and the arrow $Y_t\to Y_{t+1}$ counts in $S_\sigma(k,l)$. The arrows
$X_t\to X_{t+1}$, $0\le t<c$, are distinct arrows of the $n$-cycle $\sigma$ because $c<n$, and likewise the arrows
$Y_t\to Y_{t+1}$. So the number of rectangles of the list containing $(k,l)$ is at most $N_\sigma(k,l)$ and at
most $S_\sigma(k,l)$, hence at most the exponent of $x_{kl}$ in \eqref{eq:W}.
\end{proof}

For $0\le m\le c$ define the \emph{portion}
\begin{equation}\label{eq:portion}
 L_m=\begin{cases}B_{W_\sigma}(R_0,\dots,R_{m-1})/P(R_m),& m<c,\\ B_{W_\sigma}(R_0,\dots,R_{c-1}),& m=c.\end{cases}
\end{equation}
By Lemma~\ref{lem:feasible} and repeated use of Lemma~\ref{lem:split}(1),
\begin{equation}\label{eq:telescope}
 L_m\cge0,\qquad \sum_{m=0}^{c}L_m=W_\sigma.
\end{equation}

The portion $L_m$ goes to the following target. Let $\tau$ be $\sigma$ with the heads of $X_m$ and $Y_m$ swapped:
$\tau(X_m)=Y_{m+1}$ and $\tau(Y_m)=X_{m+1}$. Since $Y_m=\sigma^b(X_m)$, the cycle of $\tau$ through $X_m$ is
$X_m\to X_{m+b+1}\to\dots\to X_{m+n-1}\to X_m$, of length $a$, and the cycle through $Y_m$ is
$Y_m\to X_{m+1}\to\dots\to X_{m+b}=Y_m$, of length $b$. Mark the vertices $\tau^{-m}(X_m)$ and $\tau^{-m}(Y_m)$, on
the $a$-cycle and the $b$-cycle respectively; this is the backward walk of \cite[\S4, step 4]{GaneshNguyen2026}. We say the source sends $L_m$ to this target \emph{at time $m$}.

\section{Reconstruction and nesting}\label{sec:nest}

Fix a target $(\tau,u,v)$ with $u$ on the $a$-cycle and $v$ on the $b$-cycle, and let $U_t=\tau^t(u)$ and
$V_t=\tau^t(v)$; these have periods $a$ and $b$. For a time $0\le m<n$, let $\sigma_m$ be $\tau$ with the heads of
$U_m$ and $V_m$ swapped. It is an $n$-cycle, and $\sigma_m^b(U_m)=V_m$, because $\sigma_m$ runs from $U_m$ to
$V_{m+1}$ and around the $b$-cycle back to $V_m$ in $b$ steps. Rewinding $m$ steps gives a source
$(\sigma_m,\sigma_m^{-m}(U_m))$ whose trajectories satisfy $X_m=U_m$ and $Y_m=V_m$, and swapping its heads at
time $m$ returns $(\tau,u,v)$. Conversely, the source sending a portion to $(\tau,u,v)$ at time $m$ must be this
one. Call $m$ \emph{eligible} if this source has no crossing step before step $m$, that is, if it actually sends a
portion at time $m$. Thus the portions received by $(\tau,u,v)$ are indexed by its eligible times, one each. Write
$X^{(m)}_t$, $Y^{(m)}_t$ for the trajectories of the source reconstructed at time $m$.

\begin{lemma}\label{lem:recon}
For $0\le t\le m$,
\[
 X^{(m)}_t=\begin{cases}U_t,& m-t<a,\\ V_{t+a},& m-t\ge a,\end{cases}\qquad
 Y^{(m)}_t=\begin{cases}V_t,& m-t<b,\\ U_{t+b},& m-t\ge b.\end{cases}
\]
\end{lemma}
\begin{proof}
The permutations $\sigma_m$ and $\tau$ differ only at $U_m$ and $V_m$, and $\sigma_m(V_m)=U_{m+1}$,
$\sigma_m(U_m)=V_{m+1}$. Walking backwards from $U_m$ under $\sigma_m$ follows the $a$-cycle of $\tau$ for $a-1$
steps, to $U_{m-a+1}=U_{m+1}$, whose $\sigma_m$-preimage is $V_m$; from there it follows the $b$-cycle backwards.
Since $m<n=a+b$, it never returns to $U_m$. This is the first formula; the second is the same walk from $V_m$.
\end{proof}

\begin{lemma}[Nesting]\label{lem:nest}
Let $m$ be eligible and suppose $U_m<V_m$. Then for $0\le t\le m$
\begin{equation}\label{eq:sandwich}
 U_t\le X^{(m)}_t<Y^{(m)}_t\le V_t.
\end{equation}
In particular the steps $0,\dots,m-1$ of the target are uncrossed. If $m<m'$ are both eligible, then
\begin{enumerate}
\item for every $t<m$, the rectangle of step $t$ of the source reconstructed at $m'$ is contained in the rectangle
 of step $t$ of the source reconstructed at $m$;
\item the rectangle of step $m$ of the source reconstructed at $m'$ is contained in the rectangle $T_m$ of step $m$
 of the target, and that step of the target is uncrossed.
\end{enumerate}
The same holds with all inequalities reversed when $U_m>V_m$.
\end{lemma}
\begin{proof}
Eligibility says the order of $X^{(m)}_t$ and $Y^{(m)}_t$ is constant for $0\le t\le m$, and at $t=m$ it is
$U_m<V_m$; so $X^{(m)}_t<Y^{(m)}_t$ throughout. Prove the outer inequalities of \eqref{eq:sandwich} by downward
induction on $t$. At $t=m$ they are equalities. If $X^{(m)}_t=V_{t+a}$ then $t+a\le m$, and the induction
hypothesis at $t+a$ gives $V_{t+a}>U_{t+a}=U_t$. If $Y^{(m)}_t=U_{t+b}$ then $t+b\le m$ and
$U_{t+b}<V_{t+b}=V_t$. In the other cases the inequalities are equalities.

Now let $m<m'$ be eligible. Then $U_{m'}<V_{m'}$: otherwise the reversed form of \eqref{eq:sandwich} for $m'$ would give $U_m>V_m$. So \eqref{eq:sandwich} holds for $m'$. For $t\le m$, Lemma~\ref{lem:recon} shows that passing from $m$ to $m'$ either
keeps $X_t$ or changes it from $U_t$ to $V_{t+a}=X^{(m')}_t\ge U_t$, and either keeps $Y_t$ or changes it from $V_t$
to $U_{t+b}=Y^{(m')}_t\le V_t$. So the interval $[X^{(m')}_t,Y^{(m')}_t]$ lies inside $[X^{(m)}_t,Y^{(m)}_t]$ for
$t\le m$; applying this at $t$ and $t+1$ gives (1). For (2), \eqref{eq:sandwich} for $m'$ at times $m$ and $m+1$
places the rectangle of cuts of the step-$m$ arrows of the source reconstructed at $m'$ inside $[U_m,V_m)\times[U_{m+1},V_{m+1})$, which is
$T_m$, and shows $U_{m+1}<V_{m+1}$.
\end{proof}

So a target whose step $m$ is crossing has no eligible time after $m$.

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

Fix a target $(\tau,u,v)$ with $W=W_\tau$, and for each eligible $m$ let $\mathcal R_m$ be the list of rectangles of
steps $0,\dots,m-1$ of the source $\sigma_m$ reconstructed at time $m$, and $H_m=B_W(\mathcal R_m)$. Both steps
$m$ (of $\tau$ and of $\sigma_m$) have the rectangle $T_m$, and exactly one of them is crossing.

\emph{Case 1: step $m$ of $\tau$ is uncrossed.} Then step $m$ of $\sigma_m$ is crossing, so $m$ is its first
crossing, and by Lemma~\ref{lem:swap}, $W_{\sigma_m}=W/P(T_m)$. Lemma~\ref{lem:feasible} for $\sigma_m$ says
$\mathcal R_m$ is feasible for $W/P(T_m)$, so $(\mathcal R_m,T_m)$ is feasible for $W$. The portion received is
$B_{W_{\sigma_m}}(\mathcal R_m)=H_m/P(T_m)$, and by Lemma~\ref{lem:split}(1)
\begin{equation}\label{eq:case1}
 H_m-H_m/P(T_m)=B_W(\mathcal R_m,T_m)\cge0.
\end{equation}

\emph{Case 2: step $m$ of $\tau$ is crossing.} Then step $m$ of $\sigma_m$ is uncrossed, $m$ is less than its first
crossing, and $W_{\sigma_m}=W\,P(T_m)$. Feasibility of $(\mathcal R_m,T_m)$ for $W\,P(T_m)$ makes $\mathcal R_m$
feasible for $W$, and the portion received is $B_{W_{\sigma_m}}(\mathcal R_m)/P(T_m)=H_m$. By
Lemma~\ref{lem:nest} this is the last eligible time.

Let $m_1<m_2<\dots<m_r$ be the eligible times and process them in order, keeping a balance that starts at $W$ and
drops by each portion received. We claim that before time $m_j$ the balance is $\cge H_{m_j}$. For $j=1$ this is
$W=B_W(\varnothing)\cge B_W(\mathcal R_{m_1})$, by Lemma~\ref{lem:split}(1) applied along the feasible list. If it
holds for $j<r$, then time $m_j$ is in Case 1, and after paying $H_{m_j}/P(T_{m_j})$ the balance is
$\cge B_W(\mathcal R_{m_j},T_{m_j})$ by \eqref{eq:case1}. By Lemma~\ref{lem:nest}, the first $m_j+1$ rectangles of
$\mathcal R_{m_{j+1}}$ are contained in the corresponding rectangles of $(\mathcal R_{m_j},T_{m_j})$, and
$\mathcal R_{m_{j+1}}$ is feasible for $W$ (shown in either case above). Shrinking these rectangles one at a time
and then appending the remaining ones, Lemma~\ref{lem:split} gives
$B_W(\mathcal R_{m_j},T_{m_j})\cge B_W(\mathcal R_{m_{j+1}})=H_{m_{j+1}}$, which proves the claim. At the last
eligible time the payment is at most $H_{m_r}$ in either case, so the final balance is $\cge0$.

Every portion of every source is received by exactly one target at one eligible time, and by
\eqref{eq:telescope} the portions of a source add up to its weight. Summing the final balances over all targets
gives $G_{a,b}\cge0$, which is \eqref{eq:G}. \qed

\section{Remarks}\label{sec:remarks}

\subsection*{Why the totally nonnegative argument does not transfer directly}
Ganesh and Nguyen reduce the totally nonnegative case to evaluating the character on products of elements
$1+s_i$ of $\mathbb C[\mathfrak S_n]$ \cite{GaneshNguyen2026}. A $TP_2$ matrix need not be such a product, even up
to the class-function level: the sign character is $\ge0$ on every nonnegative combination of such products, and on
the weighted permutation sum of a matrix it is the determinant. The point $q_{12}=q_{21}=1$, $q_{kk}=1$ for
$3\le k<n$, all other $q_{kl}=0$, gives a matrix in $TP_2$ whose leading $3\times3$ block is
$\left(\begin{smallmatrix}1&1&1\\1&1&2\\1&2&4\end{smallmatrix}\right)$, of determinant $-1$; the whole determinant
is $-512$ at $n=6$ and $-134{,}217{,}728$ at $n=9$, with every $2\times2$ minor nonnegative. What survives is the
switch itself, which is why the portions above are polynomials and not single permutations.

\subsection*{Computational audit}
Every combinatorial statement used above was checked exhaustively, by two programs written independently, for
all $(a,b)$ with $a>b\ge2$ and $n\le8$ (and $n\le9$ in one of them): feasibility in Lemma~\ref{lem:feasible}, the
bijection between pairs (source, time) and pairs (target, eligible time), Lemma~\ref{lem:recon}, the sandwich
\eqref{eq:sandwich} and both containments of Lemma~\ref{lem:nest}, the weight relations and feasibility in both
cases of Section~\ref{sec:proof}, and, as a consistency check of the normalisation, the marked-object sum in
\eqref{eq:G} against a direct evaluation of $F_{a,b}(A(q))$ at fixed rational points. Both programs report the same number of transfers, for example $70{,}140$ for $(6,2)$ and
$75{,}154$ for $(5,3)$, and no failures. Planted errors (an exponent off by one, omitting the rewind, a stricter
feasibility test, a shrunken rectangle, reversed nesting) are each detected. The proof does not depend on these
checks.

\subsection*{More rows}
For three rows, Question~2.9 asks about $TP_3$ matrices. No surjective parametrisation of the positive $TP_3$ matrices (up to
diagonal scaling) by independent variables $x_i\ge1$ in which every permutation weight is a monomial is known to
the author, and a charging argument would presumably need three trajectories and
two switches. Whether any nesting property survives is open.

\section*{Declaration on the use of AI tools}
This work was produced with AI assistance under the author's direction. The charging proof of
\eqref{eq:G} (Sections~\ref{sec:rect} to~\ref{sec:proof}) was found by OpenAI's Codex, given the results and failed
routes of \cite{Jandhyala2026} and the paper \cite{GaneshNguyen2026}. Anthropic's Claude (Opus 5.5), the lead model,
checked every step of the proof by hand, wrote an independent audit program, and wrote this paper. A referee review by Codex, and a check of the
resulting fixes, led to corrections, including the attribution to \cite{GaneshNguyen2026} and the citation of
\cite{Tang2026}. The earlier
results this paper builds on are credited in \cite{Jandhyala2026}. The author is responsible for the content.

\section*{Data availability}
The two audit programs and their outputs, and the mutation harness, are the ancillary files of this preprint:
\texttt{audit.py} with \texttt{run\_mutants.py} and the planted-error variants \texttt{mut\_*.py}, and the
separately written C++ audit (embedded in \texttt{audit\_cpp.py}, which compiles and runs it) and
\texttt{independent.py}, with their logs.


\begin{thebibliography}{10}
\bibitem{DongWuGao2026} X.~Dong, T.~Wu and X.~Gao, On the nonnegativity of monomial immanants for hook partitions,
arXiv:2609.36665 (2026).
\bibitem{GaneshNguyen2026} A.~Mangudy Venkata Ganesh and S.~Nguyen, Stembridge's monomial characters conjecture for
two-row partitions, arXiv:2612.02797 (2026).
\bibitem{Jandhyala2026} V.~Jandhyala, Two-row monomial immanants on $TP_2$ matrices: all cases with $n\le8$, rank
two, and the rank-one layer, preprint (2026), \href{https://doi.org/10.5281/zenodo.24756558}{doi:10.5281/zenodo.24756558}.
\bibitem{Pylyavskyy2026} P.~Pylyavskyy, Cylindrical dimers and monomial immanants, arXiv:2611.29860 (2026).
\bibitem{Stembridge1992} J.~R.~Stembridge, Some conjectures for immanants, \emph{Canad. J. Math.} \textbf{44}
(1992), 1079-1099.
\bibitem{Tang2026} Q.~Tang, Monomial immanants of totally nonnegative matrices, Hexagon preprint 2611.00219v3
(2026), \url{https://hexagonmath.org/2611.00219v3}.
\bibitem{Wolfgang1997} H.~L.~Wolfgang, \emph{Two interactions between combinatorics and representation theory:
monomial immanants and Hochschild cohomology}, Ph.D. thesis, Massachusetts Institute of Technology, 1997.
\end{thebibliography}
\end{document}